\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Which lists can be made equal by pairwise averages},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem*{example}{Example}

\DeclareMathOperator{\oddpart}{odd}

\title{Which lists can be made equal by pairwise averages}
\author{Vamshi Jandhyala}
\date{}

\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
A move replaces two entries of a list of rational numbers by two copies of their average. Coviello Gonzalez
and Chrobak (2020), writing about mixing graphs for microfluidic droplets, determined which lists can be made
constant by finitely many moves. We give a new constructive proof of their classification. Translate a nonconstant list so that its first entry
is $0$ and scale it to coprime integers $z_1,\dots,z_n$. For $n=3$ the list can be made constant exactly when its
entries are in arithmetic progression. For every other $n$ it can be made constant exactly when the odd part of
$n$ divides $z_1+\dots+z_n$. Our proof runs by induction on $n$ and prints the moves. For odd $n\ge7$ the key
step realises the inverse of a sequence of averages by further averages, which gives the operation
$x_i\mapsto x_i+x_j-x_\ell$ on the values of equal pairs and with it a Euclidean algorithm. The proof of this
classification (Theorem~1) is formalised in the Lean proof assistant; the density corollary is not.
\end{abstract}

\section{The question}

A move picks two entries $a$ and $b$ of a list and replaces both by $(a+b)/2$. The mean never changes, so the
only possible end state is every entry equal to the mean. jh w asked on MathOverflow which lists of rationals
reach it in finitely many moves~\cite{MO}.

Lists of length a power of two always can: average in pairs, then pairs of pairs, and so on. Shi, Li, Johansson
and Johansson showed that for every other length the generic real list cannot~\cite{SLJJ16}. In the comments
on the question Brendan McKay noted that three numbers can be made equal exactly when they are in arithmetic
progression. An earlier note~\cite{FN} showed that for five numbers the shortest solution can need arbitrarily
many moves, so no answer can come from searching a bounded number of moves.

The full answer had already been found, in another setting, by Coviello Gonzalez and Chrobak~\cite{CC20}. They
study mixing graphs for microfluidic chips, in which a micro-mixer receives droplets of concentrations $a$ and
$b$ and emits two droplets of concentration $(a+b)/2$. A multiset is perfectly mixable when some mixing graph
turns it into copies of its average, which is exactly our question. Their Theorem~1(a) characterises the
perfectly mixable multisets of every size $n\ge4$ by a congruence condition (MC), with separate arguments for
five and six entries in their Sections~5.3 and~5.4, and the discussion after it gives the arithmetic
progression criterion for three entries. Their results also bound the size of the mixing graph by a polynomial
in the input and the precision of the intermediate values.

Theorem~\ref{thm:main} below is their classification, stated in the normalised coordinates $z_i$. Condition (MC)
asks, for each odd $b$, that if all entries are congruent modulo $b$ then so is the mean. Applied to the
integers $nz_1,\dots,nz_n$, whose mean is $z_1+\dots+z_n$, it is the divisibility in part (b): as $z_1=0$ and
$\gcd(z_1,\dots,z_n)=1$, the $nz_i$ are all congruent modulo an odd $b$ exactly when $b$ divides $n$, so (MC)
says that every odd divisor of $n$ divides the sum.

What is new here is the proof. Its sufficiency half is an induction on $n$ through a pairing lemma
(Section~3), a descent on the values of equal pairs for five and six entries (Sections~5 and~6), and for odd
$n\ge7$ a way of undoing a path of averages by further averages, which turns averaging into subtraction and
gives a Euclidean algorithm (Section~7). The whole proof of Theorem~\ref{thm:main} is checked in Lean
(Section~8).

For a nonconstant list $x\in\mathbb Q^n$, write $z_i=(x_i-x_1)/\delta$, where $\delta>0$ generates the
additive group spanned by the differences $x_i-x_j$. Then $z_1=0$, the $z_i$ are integers and
$\gcd(z_1,\dots,z_n)=1$. Write $\oddpart(n)$ for $n$ with every factor $2$ removed.

\begin{theorem}[Coviello Gonzalez and Chrobak~\cite{CC20}]\label{thm:main}
Let $x\in\mathbb Q^n$ be nonconstant, with $z$ as above.
\begin{enumerate}
\item[(a)] If $n=3$, the list can be made constant if and only if its entries are in arithmetic progression.
\item[(b)] If $n\ne3$, the list can be made constant if and only if $\oddpart(n)$ divides $z_1+\dots+z_n$.
\end{enumerate}
\end{theorem}

The condition in (b) does not depend on which entry is subtracted: using $x_j$ instead of $x_1$ changes the sum
by $n(x_1-x_j)/\delta$, a multiple of $n$. It also has a cleaner form. All entries lie in $x_1+\delta\mathbb Z$,
and the condition says that the mean $\mu$ lies in $x_1+\delta\,\mathbb Z[\tfrac12]$, since
$(\mu-x_1)/\delta=(z_1+\dots+z_n)/n$ is a dyadic rational exactly when $\oddpart(n)$ divides the sum.

\begin{example}
The list $(0,0,0,0,5)$ has mean $1$, an integer, yet it cannot be made constant: here $\delta=5$, so
$z=(0,0,0,0,1)$ and $5\nmid 1$. The list $(40,0,32,29,29)$ of~\cite{FN} has $z=(0,-40,-8,-11,-11)$ with
sum $-70$, and $5\mid 70$.
\end{example}

So the generic real list of length $n$ fails when $n$ is not a power of two~\cite{SLJJ16}, yet solvable lists
are found arbitrarily close to any real list. This follows quickly from Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:dense}
For $n\ge4$ the lists in $\mathbb Q^n$ that can be made constant are dense in $\mathbb R^n$.
\end{corollary}

\begin{proof}
Given $y\in\mathbb R^n$ and a large integer $N$, round each $Ny_i$ to an integer $w_i$. Change $w_2$ by at
most $n$ so that $w_2\equiv w_1+1\pmod n$, then $w_3$ by at most $n$ so that $n$ divides $w_1+\dots+w_n$. The
gcd $g$ of the differences of $w$ divides $w_2-w_1$ and so is prime to $n$. Then $\sum_i z_i=(\sum_i w_i-nw_1)/g$
is a multiple of $n$, so $w/N$ can be made constant, and it lies within $(2n+1)/N$ of $y$ in every coordinate.
\end{proof}

\section{Necessity}

Moves commute with every map $t\mapsto\alpha t+\beta$ with $\alpha\neq0$, so we may work with $z$ in place of
$x$. The average of two numbers in $\mathbb Z[\tfrac12]$ is again in $\mathbb Z[\tfrac12]$, so every entry
ever reached is a dyadic rational. If the list becomes constant, its value is the mean $(z_1+\dots+z_n)/n$,
which is therefore dyadic, and so $\oddpart(n)$ divides the sum.

For $n=3$, suppose the list is not an arithmetic progression. Averaging two equal entries changes nothing,
so consider the first move that changes the list. It averages two entries $p\ne q$ to $m=(p+q)/2$, and the
third entry $r$ differs from $m$ because $r$ is not the average of the other two. The list is now
$(m,m,r)$ with $m\ne r$. Every move keeps this shape, two equal entries and a third that differs: averaging the
two equal ones does nothing, and averaging $m$ with $r$ gives $(\tfrac{m+r}2,m,\tfrac{m+r}2)$. So the list
never becomes constant. Conversely, if the entries are in arithmetic progression, averaging the two ends
finishes in one move. This proves (a) and the necessity in (b).

\section{Sufficiency: the setting}

From now on $n\ne3$ and $\oddpart(n)$ divides $\sum z_i$, so the mean of $z$ is $c/2^e$ for some integers $c$
and $e\ge0$. The list $y_i=2^ez_i-c$ is an affine image of $z$, so it suffices to make $y$ constant. Its
entries are integers that sum to $0$, and the gcd of their differences is $2^e$. Hence for every odd prime $p$
dividing $n$, the $y_i$ are not all congruent modulo $p$. We prove by induction on $n$:

\begin{quote}
$(\ast)_n$\quad If $n\ne3$ and $y_1,\dots,y_n$ are integers with sum $0$ that are not all congruent modulo
any odd prime dividing $n$, then $y$ can be made constant.
\end{quote}

The target is the list of zeros. Two conventions keep the bookkeeping short. Positions may be relabelled in the
description, since we can keep track of where each value sits. And a list may be replaced by any nonzero
multiple of itself, since moves commute with scaling. So a formula for the next list ``up to scale'',
together with the pairs to average, specifies actual moves.

For $n\le2$ there is nothing to prove, as one move suffices. Let $n\ge4$ and $k=\lfloor n/2\rfloor$.

\subsection*{Pairing}

Split the positions into $k$ pairs and, when $n$ is odd, one singleton. Averaging each pair and doubling
gives a list in which pair $i$ holds two copies of its old sum $\sigma_i$, and the singleton $s$ becomes $2s$.
The sum is still zero.

\begin{lemma}[pairing]\label{lem:pairing}
The pairs can be chosen so that the new values, the sums $\sigma_1,\dots,\sigma_k$ together with $2s$ when $n$
is odd, are not all congruent modulo any odd prime dividing $n$.
\end{lemma}

\begin{proof}
Start from any partition. Call an odd prime $p\mid n$ bad if all the new values are congruent modulo $p$,
say to $h$. Some pair then holds two entries $\alpha\not\equiv\beta\pmod p$; call it pair $i$. Otherwise each pair holds two
entries congruent to $h/2$, the singleton is congruent to $h/2$ as well, and all the $y_i$ are congruent
modulo $p$.

Take any other pair $j=\{\gamma,\delta\}$. Since $\alpha\not\equiv\beta$, the entry $\gamma$ differs modulo $p$
from one of them, say from $\alpha$. Exchange $\alpha$ and $\gamma$. The two sums become $h+(\gamma-\alpha)$
and $h-(\gamma-\alpha)$ modulo $p$, which differ because $p$ is odd. So $p$ is no longer bad, and the
other sums are unchanged.

Such an exchange must not make a good prime $q$ bad. We claim each good $q$ rules out at most one choice of the
other pair. If exchanging with $j$ makes all values congruent to $h_q$ modulo $q$, then every value
outside the two affected pairs was already $h_q$. The two affected sums have total $2h_q$ both before and
after, and they were not both $h_q$ before, as $q$ was good; so neither was. Now suppose two different pairs
$j$ and $j'$ were both ruled out, with values $h_q$ and $h'_q$. When $n$ is odd, the singleton is untouched in
both exchanges, so $h_q=h'_q$. When $n$ is even and $k\ge4$, some pair outside $\{i,j,j'\}$
is untouched in both, and again $h_q=h'_q$. Exchanging with $j$ forces the sum of $j'$ to be $h_q$, and
exchanging with $j'$ forces it to differ from $h'_q=h_q$, a contradiction. When $n$ is even and $k\le3$, $n$
is $4$ or $6$ and has at most one odd prime factor, so there is no other prime to protect.

There are $k-1$ choices of the other pair. Let $\omega$ be the number of odd primes dividing $n$. Their product
is at most $n\le 2k+1<3^k$, so $3^\omega<3^k$ and $\omega<k$. At most $\omega-1<k-1$ choices are ruled out,
so a safe exchange exists. It strictly reduces the number of bad primes. Repeating it gives the required
partition. Only then are the averages carried out.
\end{proof}

\section{Even lengths other than six}

Let $n=2k$ with $k\ne3$. After pairing, the list is $(\sigma_1,\sigma_1,\dots,\sigma_k,\sigma_k)$. The
representatives $\sigma_1,\dots,\sigma_k$ are integers with sum $0$, $k$ and $n$ have the same odd prime
factors, and by Lemma~\ref{lem:pairing} the $\sigma_i$ are not all congruent modulo any of them. Since $k<n$
and $k\ne3$, $(\ast)_k$ gives moves that make the representatives zero. Perform each of them twice, once on
each copy, and the whole list becomes zero. This settles every $n=2k$ with $k\ne3$, given the odd case, by
induction.

\section{Five entries}

After pairing, the list is $(a,a,b,b,c)$ with $c=-2a-2b$. If $a\equiv b\pmod5$ then $c\equiv-4a\equiv a$, so by
Lemma~\ref{lem:pairing} we have $a\not\equiv b\pmod 5$. Two operations on the pair values $(a,b)$ are
available.

\begin{itemize}
\item[$A$:] average one $a$ with one $b$, and the other $a$ with $c$. Up to the factor $2$ the list becomes
$(a',a',b',b',c')$ with $(a',b')=(a+b,\,-a-2b)$; the leftover $b$ becomes $2b=-2a'-2b'$.
\item[$C$:] average one $a$ with $c$, giving two copies of $u=(-a-2b)/2$; then one $u$ with one $b$, and the
other $u$ with the remaining $a$. Up to the factor $-4$ the pair values become $(a,\,2b-a)$, and the leftover
$b$ becomes $-4b$.
\end{itemize}

Both operations multiply $b-a$ by $2$ modulo $5$, so $a\not\equiv b$ is preserved. Let
$H=\max(|a|,|b|,|a+b|)$.

If $a$, $b$ or $a+b$ is zero, finish directly. For $a=0$ the list is $(0,0,b,b,-2b)$: average a zero with
$-2b$ and then each resulting $-b$ with a $b$. The case $b=0$ is symmetric, and for $a+b=0$ the list is
$(a,a,-a,-a,0)$. Otherwise swap the roles of $a$ and $b$, and negate everything, as needed so that
$a\ge|b|>0$; neither step changes $H$ or the condition modulo $5$.

If $b>0$, then $a>b$, since $a=b$ would make them congruent, and $H=a+b$. Apply $C$. As $0<b<a$ we have
$|2b-a|<a$, so the new height is $\max(a,2b)<a+b$.

If $b=-d$ with $0<d\le a$, then $H=a$. Apply $A$, giving $(a-d,\,2d-a)$ with sum $d$. If $d=a$ this has a
zero entry. If $0<d<a$, all three of $|a-d|$, $|2d-a|$ and $d$ are below $a$.

So $H$, a positive integer, strictly decreases until a zero appears, and the list is made constant.

\section{Six entries}

After pairing, the list is $(a,a,b,b,c,c)$ with $a+b+c=0$, not all congruent modulo $3$. If one value is zero,
the other two are $v$ and $-v$, and two moves finish. Otherwise two of the three values have the same sign;
relabel and negate so that $0<a\le b$, and $c=-a-b$. Here $a\ne b$, since $a=b$ gives $c=-2a\equiv a\pmod 3$.

Average one $b$ with one $c$, giving two copies of $-a/2$, and one $a$ with the other $c$, giving two copies
of $-b/2$. Average one $-b/2$ with the remaining $b$, and the other with the remaining $a$. Up to the factor
$4$ the list becomes
\[
(-2a,-2a,\;b,b,\;2a-b,2a-b).
\]
Modulo $3$ the three values are $a$, $b$ and $c$ again, so the condition is preserved. The largest absolute
value was $a+b$ and is now $\max(2a,b)$, which is smaller because $a<b$. Repeating, the list is made constant.

\section{Odd lengths from seven}

Let $n=2k+1$ with $k\ge3$. After pairing there are two copies of each of $x_1,\dots,x_k$ and a singleton
$s=-2(x_1+\dots+x_k)$, not all congruent modulo any odd prime dividing $n$. The singleton is always determined
by the pair values. The aim of this section is the operation
\begin{equation}\label{eq:euclid}
x_i\;\leftarrow\;x_i+x_j-x_\ell\qquad(i,j,\ell\ \text{distinct}),
\end{equation}
with every other pair value unchanged, up to a common scale. Averages can only bring values together; the
point is that a cleverly chosen sequence of them can also act as a subtraction.

\subsection*{A path of averages and its inverse}

Average the singleton with one copy of $x_1$, the other copy of $x_1$ with one copy of $x_2$, and so on, ending
with one copy of $x_{k-1}$ averaged with one copy of $x_k$. These $k$ moves use each position at most once.
After doubling, the pair values are
\[
Tx=(s+x_1,\;x_1+x_2,\;\dots,\;x_{k-1}+x_k),
\]
and the unused copy of $x_k$ is the new singleton $2x_k$. The map $T$ is linear and invertible: $x_k$ is minus
the sum of the entries of $Tx$, and the other $x_i$ follow in turn. We need its inverse as a sequence of moves.

Label the positions by $\mathbb Z/n\mathbb Z$, with the singleton at $0$ and the two copies of each pair at
opposite labels $v$ and $-v$. A list is then a function $X$ on $\mathbb Z/n\mathbb Z$ with $X(-v)=X(v)$ and
$\sum_vX(v)=0$. For a unit $d$ modulo $n$, define
\[
(L_dX)(v)=X(v-d)+X(v+d).
\]
For $d=1$, put $x_i=X(2i)$ for $1\le i\le k$. The labels $2,4,\dots,2k$ and their negatives cover every
nonzero label once, so these are the pair values. At the odd labels $2i-1$ we get $X(2i-2)+X(2i)$, which is
$s+x_1$ for $i=1$ and $x_{i-1}+x_i$ otherwise; at $0$ we get $2X(1)=2X(2k)=2x_k$. So $L_1$ is exactly $T$,
read with the inputs at the even labels and the outputs at the odd ones. Since multiplication by $d$
permutes the labels and commutes with $v\mapsto-v$, every $L_d$ is $T$ after a relabelling of positions, and
so is realised by $k$ moves.

As $n$ is odd, there is $r\ge1$ with $2^r=1+mn$ for some integer $m$. Expanding the product of the
$L_{2^i}$ over the independent choices of sign,
\[
(L_{2^{r-1}}\cdots L_2L_1X)(v)=\sum_{\epsilon\in\{\pm1\}^r}X\Bigl(v+\sum_{i<r}\epsilon_i2^i\Bigr)
=\sum_{j=0}^{2^r-1}X\bigl(v-(2^r-1)+2j\bigr).
\]
The arguments advance in steps of $2$, a unit modulo $n$. The first $mn$ of them run $m$ times through every
label, contributing $m\sum_wX(w)=0$, and the last one is $v-mn+2mn\equiv v$. So the product is the identity,
and $L_1^{-1}=L_{2^{r-1}}\cdots L_2$ is a sequence of moves. This realises $T^{-1}$.

\subsection*{One relabelling, two operations}

Apply $T$, exchange the labels of the first two output pairs, and apply $T^{-1}$. Writing $y=Tx$, the exchange
adds $(y_2-y_1)(1,-1,0,\dots,0)=-(x_2-s)\,Te_1$ to $y$, because $s=-2\sum x_i$ gives $Te_1=(-1,1,0,\dots,0)$. So
the net effect is $x\mapsto x+(s-x_2)e_1$. Renaming the pairs, for any distinct $i,j$ we have the
\emph{reflection}
\[
R_{ij}:\quad x_i\leftarrow x_i+s-x_j,\qquad s\leftarrow 2x_j-s,
\]
with every other pair value unchanged; the new singleton follows from the zero sum.

\begin{example}
For $n=7$ take $r=3$. Starting from $(1,1,2,2,3,3,-12)$, with pair values $1,2,3$ and singleton $-12$,
average positions $(7,1)$, $(2,3)$, $(4,5)$, then $(6,7)$, $(1,2)$, $(3,4)$, then $(5,1)$, $(2,6)$, $(7,3)$.
The result is $(2,-13,3,16,2,-13,3)/8$: the pair values are now $-13,2,3$ and the singleton is $16$, as
$R_{12}$ predicts.
\end{example}

Two consequences do all the work.

\begin{itemize}
\item Applying $R_{ij}$ and then $R_{i\ell}$ changes $x_i$ by $(s-x_j)+(2x_j-s-x_\ell)=x_j-x_\ell$ and nothing
else among the pairs. This is~\eqref{eq:euclid}; it needs $k\ge3$.
\item Applying $R_{ij}$ and then averaging one copy of the new $x_i$ with the new singleton gives two copies of
$\tfrac12\bigl((x_i+s-x_j)+(2x_j-s)\bigr)=\tfrac12(x_i+x_j)$, and the spare copy becomes the singleton. This is
the \emph{midpoint} operation $x_i\leftarrow(x_i+x_j)/2$, with every other pair value unchanged.
\end{itemize}

\subsection*{A binary Euclidean algorithm}

Divide all values by $g=\gcd(x_1,\dots,x_k)$, which also divides $s$. No odd prime $p\mid n$ divides $g$, since
otherwise every value is $0$ modulo $p$. So the condition survives the division, and we may assume
$\gcd(x_1,\dots,x_k)=1$. Let $D$ be the gcd of the differences $x_i-x_1$. If an odd prime $p\mid n$ divided $D$,
all pair values would be congruent to $x_1$ modulo $p$, and so would $s\equiv-2kx_1\equiv x_1$, since
$-2k=1-n$. So $D\ne0$ and $\gcd(D,n)=1$.

Keep pair $1$ fixed as a base, of value $t$, and write $\delta_i=x_i-t$ for $i\ge2$. By~\eqref{eq:euclid} with
$\ell=1$ or $j=1$ we can add any $\delta_j$ to, or subtract it from, any other $\delta_i$, and by the midpoint
operation with the base we can halve any even $\delta_i$. Neither changes the odd part of
$\gcd(\delta_2,\dots,\delta_k)$. Halve every nonzero $\delta_i$ until it is odd; while two are nonzero,
replace the larger in absolute value by the difference of absolute values, which is even, and halve again. The
sum of the $|\delta_i|$ strictly decreases, so after relabelling we reach
\[
(t,\;t+d,\;t,\;\dots,\;t),\qquad |d|=\oddpart(D).
\]
No odd prime divides all the pair values at any stage: \eqref{eq:euclid} is invertible over $\mathbb Z$, and
if an odd prime divides $t$ and $(x_i+t)/2$ it divides $x_i$. As $d$ is odd, $\gcd(t,d)=\gcd(t,t+d)$ has no
prime factor at all, so $\gcd(t,d)=1$.

Now apply $R_{31}$. Pair $3$ takes the value of the old singleton, $-2kt-2d$, so the differences from the base
are $d$ and $-(nt+2d)$, whose gcd equals $\gcd(d,nt)=1$. Running the same reduction gives
\[
(u,\;u+\epsilon,\;u,\;\dots,\;u),\qquad \epsilon=\pm1.
\]
With a unit difference available, \eqref{eq:euclid} moves pair $3$ by $\pm1$ at a time, until it is $0$. Run
the reduction once more with this zero pair as base. Every pair but one becomes $0$, and the last has some value
$v$, with singleton $-2v$. Average the singleton with a zero, giving two copies of $-v$, and average each with a
copy of $v$. Every entry is now $0$.

This completes the proof of $(\ast)_n$ for every $n\ne3$, and so of Theorem~\ref{thm:main}. \qed

\begin{remark}
The construction is explicit, and a program that follows it prints the moves for any solvable list. Its length
is not optimised: by~\cite{FN} the number of moves needed is unbounded even for $n=5$.
\end{remark}

\section{Verification}

Theorem~\ref{thm:main} is formalised in Lean~4 with Mathlib~\cite{mathlib}, for every $n$ and using only the
standard axioms. Corollary~\ref{cor:dense} is not formalised. The formal statements are the divisibility form of (b), the mean form $\mu\in x_1+\delta\,\mathbb Z[\tfrac12]$,
and (a). The formal proof follows the one above, with two local changes: the case $n=3$ uses the invariant
that no move creates an entry equal to the mean, and the reflection is built directly on $\mathbb Z/n\mathbb Z$. Independently, a Python program follows the
construction, replays the moves in exact arithmetic on thousands of lists, and compares its decisions with a
complete search on small lists. Everything is at
\url{https://github.com/jvvk/mathematics/tree/main/pairwise-averaging-classification}.

\paragraph{Acknowledgements.} jh w asked the question on MathOverflow~\cite{MO}; the remarks in its comments
are credited above. The Hexagon moderator pointed out~\cite{CC20}, which an earlier version of this note
missed. OpenAI's Codex (gpt-6.3-astra) found the proof. Anthropic's Claude (Opus~5.5) checked it
line by line, wrote the Lean formalisation and the independent programs, and drafted this text. The author takes
responsibility for the content.

\bigskip
\noindent Vamshi Jandhyala, London, UK.


\begin{thebibliography}{9}
\bibitem{MO} jh w, Make $n$ numbers equal using pairwise averages, MathOverflow question 421671 (3 May 2022),
\url{https://mathoverflow.net/q/421671}, accessed 29 December 2026.
\bibitem{CC20} M.~Coviello Gonzalez and M.~Chrobak, Towards a theory of mixing graphs: a characterization of
perfect mixability, \emph{Theoret. Comput. Sci.} \textbf{845} (2020) 98--121,
\href{https://doi.org/10.1016/j.tcs.2020.09.007}{doi:10.1016/j.tcs.2020.09.007}; preprint
\href{https://arxiv.org/abs/1806.08875}{arXiv:1806.08875}.
\bibitem{SLJJ16} G.~Shi, B.~Li, M.~Johansson and K.~H.~Johansson, Finite-time convergent gossiping,
\emph{IEEE/ACM Trans. Networking} \textbf{24} (2016) 2782--2794,
\href{https://doi.org/10.1109/TNET.2015.2484345}{doi:10.1109/TNET.2015.2484345}.
\bibitem{FN} V.~Jandhyala, Five numbers, many averages, preprint (10 October 2026),
\url{https://github.com/jvvk/mathematics/tree/main/five-numbers-many-averages}.
\bibitem{mathlib} The mathlib Community, The Lean mathematical library, in \emph{Proceedings of the 9th ACM
SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, 367--381,
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.
\end{thebibliography}
\end{document}